\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,left=1.13in,right=1.13in,top=1.06in,bottom=1.04in,headheight=23pt,headsep=20pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{00645F}
\definecolor{ink}{HTML}{182C3D}
\definecolor{slate}{HTML}{41596C}
\usepackage[colorlinks,allcolors=pine,pdftitle={Exceptional Hodge classes on the fourth power of a curve. Three pairings and an intersection test for surfaces},pdfauthor={J. Vincent Santini}]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\color{ink}\Large\bfseries}{\textcolor{pine}{\thesection}}{.6em}{}
\titlespacing*{\section}{0pt}{1.1ex}{1.1ex}
\renewcommand{\headrule}{\hbox to\headwidth{\color{pine}\leaders\hrule height .55pt\hfill}}
\allowdisplaybreaks[1]
\newtheoremstyle{noteplain}{6pt}{4pt}{\itshape}{}{\bfseries\color{pine}}{.}{.45em}{}
\theoremstyle{noteplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\w}{\bigwedge}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\one}{\mathbf 1}
\newcommand{\PP}{\mathcal P}
\newcommand{\D}{\mathcal D}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{pine}#1}\enspace}
\newcommand{\nextpage}{\clearpage}
\title{Exceptional Hodge classes on the fourth power of a curve. Three pairings and an intersection test for surfaces}
\author{J. Vincent Santini}
\date{29 December 2026}
\renewenvironment{abstract}{\par\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\noindent{\color{ink}\LARGE\bfseries Exceptional Hodge classes on the\\[3pt] fourth power of a curve\par}
\vspace{5pt}
\noindent{\large\color{pine} Three pairings and an intersection test for surfaces\par}
\vspace{8pt}
\noindent\textbf{J. Vincent Santini}\hfill
\href{https://orcid.org/0009-0001-0975-2917}{\small\sffamily ORCID 0009-0001-0975-2917}\par
\smallskip
\begin{abstract}
Let $C$ be a smooth complex projective curve of genus four whose
Jacobian $X$ has the full Mumford Hodge group. Pairing the factors of
$C^4$ in three ways gives three maps on codimension-two Hodge classes
with values in the exceptional quotient of $H^2(X)\otimes H^2(X)$.
Their values sum to zero, and any two may be prescribed independently.
Their common kernel is the direct sum of the divisor-product space and a line of ordinary symmetric tensors. We give a numerical test for a surface to have a
nonzero image under at least one map. It uses intersections on $C^4$
with no choice of exceptional basis. A second test determines whether
the images span the exceptional plane. We classify permutation symmetries
forcing vanishing, give a rank formula on higher powers and compare the
test with the action on primitive cohomology. We construct no surface
with nonzero exceptional image.
\end{abstract}
\medskip
\section{Which surfaces can contribute?}
Bouchet, Hanselman, Pieper and Schiavone \cite[\S5.1]{BHPS} propose looking
for surfaces on $C^4$ that realize exceptional Hodge tensors. The total class of a proper intersection of two divisors has zero exceptional image.
Selecting a component leaves the problem open.
Every integral surface occurs with multiplicity one in some such intersection (Proposition~\ref{residual}).

Let $C$ be a smooth connected complex projective curve of genus four.
Set $X=\operatorname{Jac}(C)$, $H=\operatorname{Hg}(X)$ over $\Q$ and
$V=H^1(C,\Q)=H^1(X,\Q)$ via Abel--Jacobi pullback.
We assume that $H_\C$ acts on $V_\C$ as the image of
\[
  \SL(U_1)\times\SL(U_2)\times\SL(U_3)
  \quad\text{on}\quad U_1\otimes U_2\otimes U_3,\qquad \dim U_i=2.
\]
This is the smaller-group alternative in \cite[Thm.~0.1(iii)]{MZ}.
The representation has a finite central kernel. Scalar endomorphisms
alone would not imply this hypothesis.

The exceptional quotient on the square goes back to Hazama
\cite{Ha} and Galluzzi \cite[Prop.~4.2]{Ga}. We ask which classes on $C^4$
survive a specified projection.
For example, invariance under $(123)$ kills every pairing projection
modulo divisor products. Yet its fixed space contains a nonzero
non-divisor Hodge tensor. The distinction comes from the symmetric
fourth power, as we will see in \S4.

\lead{The main calculation.}
For a surface write $x,y,z$ for its three projections in the
two-dimensional exceptional quotient. The relation
\[
                          x+y+z=0
\]
is the only linear constraint on rational Hodge tensors.
On algebraic classes the same assertion holds with the target
restricted to the subspace realized by algebraic correspondences.
Sections 5--8 treat symmetries, components and higher powers.
Theorems~\ref{surface-test} and~\ref{individual} turn this description
into intersection tests. Section~11 compares the result
with the invariant on $X^2$ in \cite{powers}.

\vfill
\noindent{\small\color{slate}2020 MSC\enspace 14C30, 14C25, 14K05.\quad
Created with the help of my AI assistant.\\
Revised from a withdrawn note. See \S12 for the changes and the use of AI.}
\nextpage
\section{The quotient and its geometric maps}
All cohomology is rational Betti cohomology unless indicated.
Write $B^k(Y)$ for rational Hodge classes of type $(k,k)$ and $D^k(Y)$
for the span of products of $k$ divisor classes. Set
\[
 T=(V^{\otimes4})^H,\qquad W=\w^2 V,\qquad
 U=(W\otimes W)^H,\qquad
 L=U\cap D^2(X^2),\qquad E=U/L.
\]
Here $U$ lies in the K\"unneth summand of degrees $(2,2)$ on $X^2$.
The two entries denote cohomological degrees on the copies of $X$.
Invariant tensors of weight four are precisely the rational Hodge tensors
of type $(2,2)$, by the definition of the Hodge group.

\begin{lemma}\label{dim}
The dimensions of $U,L,E$ are $4,2,2$, respectively.
\end{lemma}
\begin{proof}
In $V_\C^{\otimes2}$, the alternating summands have an odd number of
alternating factors. Thus $W_\C$ is the direct sum of the trivial line
and the three pairwise inequivalent modules
$\Sym^2 U_i\otimes\Sym^2 U_j$ for $i<j$. All four are self-dual,
so $\dim U=4$. The invariant spaces in $\w^2 V$ and $V\otimes V$
each have dimension one. By the Lefschetz $(1,1)$ theorem the divisor
classes on $X^2$ are spanned by the two pullbacks $\theta_1,\theta_2$
of the principal polarization $\theta$ and the mixed class
$\lambda=m^*\theta-\theta_1-\theta_2$, where $m$ denotes addition. Only $\theta_1\theta_2$
and $\lambda^2$ have degrees $(2,2)$. The first has tensor rank one.
The mixed class is an invertible pairing between the two copies of $V^*$,
and its square acts between the second exterior powers by $-2$ times
the exterior square of that pairing. Thus the second tensor has rank $28$.
\end{proof}

Let $\PP=\{12|34,13|24,14|23\}$. The geometric action on $T$ is
$\rho(g)=\sgn(g)P_g$, where $P_g$ sends the input in slot $i$ to slot
$g(i)$. This is the left action obtained by inverse pullback. The sign
occurs once because all four cohomology degrees are odd. Put
\[
 q(v_1\otimes v_2\otimes v_3\otimes v_4)
   =(v_1\wedge v_2)\otimes(v_3\wedge v_4).
\]
On $T$ the map $q$ takes values in $U$. Write $d_{12|34}$ for its
composition with $U\to E$. Define $d_p(t)=d_{12|34}(\rho(g)t)$ for
$g$ carrying $p$ to $12|34$. This is well-defined. Within-pair switches
give two cancelling signs, and interchange of pairs is trivial on $U$
because the four summands in Lemma~\ref{dim} have symmetric invariant
forms. The triple $\D=(d_p)_{p\in\PP}$ is therefore equivariant for
permutation of its three entries.

\lead{From a surface to a tensor.}
For $z\in B^2(C^4)$ let $t(z)$ be its projection to degrees $(1,1,1,1)$.
Write $d_p(z)$ for $d_p(t(z))$. The class in $E$ records only the
exceptional part of this projection. Its vanishing alone cannot certify
that $z$ belongs to $D^2(C^4)$.

\lead{Split coordinates.}
Under the pairing induced on $W$ by the polarization, the two generators
of $L$ correspond up to nonzero scalars to the projector onto the
polarization line and the identity on $W$ (see \S8).
Writing a split operator as $(t;a,b,c)$, its class in $E$ vanishes
precisely when $a=b=c$. Over a splitting field one can use
$(a-b,b-c)$ as coordinates. The three nine-dimensional summands
can be permuted by Galois, so these are not in general a pair of
rational numbers. The quotient map $U\to E$ itself is rational.
\nextpage
\section{Algebraicity and divisor products}
Let $a:C\to X$ be the Abel--Jacobi map based at $o$ and set
$f(p_1,p_2,p_3,p_4)=(a(p_1)+a(p_2),a(p_3)+a(p_4))$.
On $W\otimes W$ define $j=t\circ f^*$, using the same K\"unneth
projection in all of degree four. The exterior algebra description of
$H^*(X)$ gives
\[
 j((u\wedge v)\otimes(w\wedge x))
  =(u\otimes v-v\otimes u)\otimes(w\otimes x-x\otimes w).
\]
Indeed $a(p)+a(q)$ pulls a degree-one class back to the sum of its two
copies. Expanding a product gives the displayed mixed terms. In particular
$qj=4\,\mathrm{id}_U$. Every $d_p$ is surjective over $\Q$.

\begin{lemma}\label{algmaps}
Write the subscript $\alg$ for classes of rational algebraic cycles.
Both $t$ and $q$ preserve algebraic classes. If
$E_\alg$ is the image in $E$ of algebraic classes in $U$, then the image
of $B^2(C^4)_\alg$ under each $d_p$ is exactly $E_\alg$.
\end{lemma}
\begin{proof}
The projector onto $H^1(C)$ is the correspondence
$\Delta_C-o\times C-C\times o$. Its fourfold external product gives $t$.
Use the normalized universal degree-zero line bundle on $C\times X$,
where $X=\operatorname{Pic}^0(C)$. Its first Chern class pulls back along
$1\times a$ to $[\Delta_C]-[o\times C]-[C\times o]$ in cohomology.
Indeed the line bundle of this difference restricts to $\mathcal O_C(p-o)$
on $C\times\{p\}$ and is trivial along $\{o\}\times C$. Thus by
universality it is the normalized pullback. Its correspondence followed by $a^*$ acts
as the identity on $H^1(C)$, since only the diagonal acts there.
Apply the correspondence in each slot, then pull back on $X^4$ by
$(x,y)\mapsto(x,x,y,y)$. This realizes $q$ by algebraic correspondences.
The reverse inclusion follows from $j/4$ and permutation of the slots.
Ordinary $f_*$ would take $H^4(C^4)$ to $H^{12}(X^2)$.
\end{proof}

\lead{The three pairing tensors.}
Let $\eta_i$ be a point class on factor $i$ and
$\delta_{ij}=[\Delta_{ij}]-\eta_i-\eta_j$. For $p=ij|kl$ put
$b_p=\delta_{ij}\delta_{kl}$ and $P=\langle b_p:p\in\PP\rangle\subset T$.
These are actual cup products, so all graded signs are included. They
are independent. For any chosen pairing, evaluate the four slots against
two mutually orthogonal symplectic pairs in the dual space, one pair for
each edge. Only the chosen matching contributes. Thus $P$ is the
three-dimensional permutation representation on $\PP$.

\begin{prop}\label{div}
$t(D^2(C^4))=P$ and $\ker(t:B^2(C^4)\to T)\subseteq D^2(C^4)$.
Moreover $q(P)=L$. Consequently $\D$ kills all products of divisors.
\end{prop}
\begin{proof}
The mixed component of a divisor on $C^4$ belongs to the single invariant
line in $V\otimes V$ on each pair, spanned by $\delta_{ij}$. Only disjoint
pairs can contribute to $t$ in a product. The other degree-four types,
up to permutation, are $(2,2,0,0)$ and $(2,1,1,0)$, generated on Hodge
classes by $\eta_i\eta_j$ and $\eta_i\delta_{jk}$, respectively.
Finally $j(L)\subseteq P$ by pullback and $qj=4$. Since $q$ is invariant
under $(12)$ and this switch interchanges two $b_p$, $\dim q(P)\le2$.
\end{proof}
\lead{Signs in a divisor product.}
Write the mixed component of $D$ at $ij$ as $c_{ij}(D)\delta_{ij}$.
For $p=ij|kl$ the coefficient of $b_p$ in $t(DD')$ is
\[
 c_{ij}(D)c_{kl}(D')+c_{kl}(D)c_{ij}(D').
\]
Both orders occur since the mixed classes have even total degree.
In slot order the matching $13|24$ requires one interchange of odd entries,
already included in $b_{13|24}$.
\nextpage
\section{What the three pairings detect}
Let $K\subset S_4$ be the Klein four group of double transpositions
and the identity. The quotient $S_4/K=S_3$ acts on $\PP$. Write $R$
for the standard two-dimensional representation, the plane of triples
with sum zero. Put $N=(\Sym^4 V)^H$, viewed inside $T$ using ordinary
symmetrization. For a vector space $F$ write
\[
 R(F)=\{(x_1,x_2,x_3)\in F^3:x_1+x_2+x_3=0\}.
\]

\begin{theorem}\label{joint}
There is an exact sequence of rational $S_4$-modules
\[
 0\longrightarrow P\oplus N\longrightarrow T
 \xrightarrow{\ \D\ }R(E)\longrightarrow 0,\qquad \dim N=1.
\]
In particular any two of the three exceptional projections determine
the third, and any two can be specified arbitrarily. For algebraic
classes the simultaneous image is exactly $R(E_\alg)$.
\end{theorem}
\begin{proof}
Over $\C$, regroup $V^{\otimes4}$ according to the three $\SL_2$
factors. On a single standard module $U_i$ the invariants in its fourth
tensor power have dimension two by
$U_i^{\otimes2}=\one\oplus\Sym^2 U_i$. Identify $U_i$ with its dual via the alternating form $\epsilon$. The products
$\epsilon_{12}\epsilon_{34},\epsilon_{13}\epsilon_{24},
\epsilon_{14}\epsilon_{23}$, denoted $a,b,c$, satisfy $a-b+c=0$.
Evaluation on two basis vectors repeated twice shows $a,b$ independent.
Double transpositions fix them, $(12)$ sends $(a,b)$ to $(-a,c)$,
and $(123)$ sends it to $(c,-a)$. Thus the ordinary slot action is
$R$, with character $(2,0,-1)$ on the three classes of $S_3$.

For $T$ the geometric action adds one sign to the tensor cube. Its
character is $(8,0,-1)$. Since all irreducibles of $S_3$ are defined over
$\Q$, we obtain over $\Q$
\[
 T\simeq\one\oplus\sgn\oplus R^{\oplus3},\qquad
 P\simeq\one\oplus R,\qquad T/P\simeq\sgn\oplus R^{\oplus2}.
\]
The sign line for the geometric action consists of the ordinary
symmetric tensors, exactly $N$. Each wedge kills this line.

The sum of the three maps factors through $T/P$ and is invariant.
There is no trivial constituent there, so the sum vanishes.
The image is a submodule of $R(E)=R\otimes E$. Every such submodule
is $R\otimes F$ for some $F\subseteq E$, by semisimplicity and
$\End_{S_3}(R)=\Q$. Its first coordinate fills $F$. Surjectivity of
$d_{12|34}$ gives $F=E$. The kernel now has dimension $8-4=4$,
exhausted by $P\oplus N$. For algebraic classes the same submodule
argument applies with Lemma~\ref{algmaps}.
\end{proof}

\noindent In particular $B^2(C^4)/D^2(C^4)\simeq T/P$ has dimension five.
The three maps together see four of those dimensions. More precisely, $\ker(\D:B^2(C^4)\to R(E))=D^2(C^4)\oplus N$,
since $P\subset D^2(C^4)$ and $\ker t\subset D^2(C^4)$.
The calculation alone does not decide the algebraicity of $N$.

\lead{Explicit lifts.}
Take $x\in E$ and choose a lift $u\in U$. The class $j(u)/4$
has first value $x$ and is fixed by the two within-pair swaps.
Its triple is consequently $(x,-x/2,-x/2)$. Permuting the slots
gives the other two such triples. In particular, a prescribed
zero-sum triple is obtained by taking the sum of the corresponding
three lifts with coefficients $2/3$. Algebraic lifts suffice whenever
all entries lie in $E_\alg$.
\nextpage
\section{Permutation symmetry and components}
For a subgroup $G\le S_4$, let $\bar G$ be its image on the matchings.
The following test requires invariance of the original cohomology class,
before any pair is wedged.

\begin{theorem}\label{rank}
For each fixed $p\in\PP$ the rank of $d_p$ on $T^G$ is zero if $G$
contains a three-cycle and two otherwise. On invariant algebraic classes
the corresponding ranks are zero and $\dim E_\alg$.
\end{theorem}
\begin{proof}
Averaging over $G$ lifts every invariant triple in the image to an
invariant tensor. On cycles the same averaging uses rational
coefficients. The entries must be constant on the $\bar G$-orbits.
A transitive action forces $(x,x,x)$ and hence $x=0$. If two orbits
occur the triples are permutations, in a fixed order, of $(x,x,-2x)$.
With three orbits they are unrestricted subject to zero sum. Thus
every single coordinate fills the target in the last two cases.

Transitivity on three letters is equivalent to divisibility of
$|\bar G|$ by three. Since the kernel has order dividing four, this
is equivalent to $3\mid |G|$, hence by Cauchy's theorem to the
presence of a three-cycle in $G$.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Image on $\PP$ & Subgroups $G$ & $\dim T^G$ & Rank of $d_p$ & Rank of $\D$\\
\midrule
Trivial & 5 & 8 & 2 & 4\\
Order two & 15 & 4 & 2 & 2\\
Order three & 5 & 2 & 0 & 0\\
Full $S_3$ & 5 & 1 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
\noindent The dimensions follow from \S4. The counts can also be read off
directly. Five subgroups lie inside $K$. Those with image of order
three are the four cyclic groups and $A_4$, since an order-three
element permutes the three nonidentity elements of $K$ transitively.
For full image the kernel is again trivial or all of $K$. An order-six
subgroup fixes the unique point fixed by its normal order-three subgroup.
This gives the four point stabilizers and $S_4$. For each image of order two its preimage is dihedral of order
eight. Outside $K$ it gives two transposition subgroups, a cyclic
group of order four, the other Klein four group and the full preimage.

\lead{A test for a proposed component.}
Suppose a surface $Z$ has some $d_p([Z])\ne0$. Its stabilizer in
$S_4$ has order dividing eight, so its orbit has size divisible by three.
If the orbit has size three, its stabilizer is the full stabilizer of a
matching. With that matching first, the three values on $Z$ must be
$(-2x,x,x)$ with $x\ne0$. In particular a three-cycle can permute
three contributing surfaces whose sum has all projections zero.
This is a necessary pattern, with no existence assertion.

\lead{Why one pairing can mislead.}
For $0\ne x\in E$, the triple $(0,x,-x)$ occurs on a rational Hodge
tensor by Theorem~\ref{joint}. Changing the pairing can therefore turn a zero
into a nonzero value. Only the simultaneous kernel is intrinsic to
the unordered four factors.

\lead{Two sorts of symmetry.}
For a cyclic group generated by $(123)$ the fixed space in $T$ is
$\Q(b_{12|34}+b_{13|24}+b_{14|23})\oplus N$.
Adjoining $(12)$ removes $N$ as well. Thus a surface invariant under
the full stabilizer of a point has a divisor-generated cohomology class
by Proposition~\ref{div}. The three-cycle alone gives a weaker conclusion.
\nextpage
\section{Equations, tautological classes and residual cycles}
The cohomological tautological ring used here is the subring of
$H^*(C^4,\Q)$ generated by the $\eta_i$ and diagonal classes
$[\Delta_{ij}]$. By the mixed-component calculation in
Proposition~\ref{div}, it equals the divisor-generated ring. This equality
is about cohomology. It makes no assertion of equality of Chow rings.

\begin{cor}\label{surfaces}
All three exceptional projections vanish on the total class of a proper
intersection of two divisors, on the degree-four part of the tautological
ring, and on a pullback of a polynomial in divisor classes of total
codimension two. If $D_1\cdot D_2=\sum m_i Z_i$, then
\[
 \sum_i m_i\D([Z_i])=0 .
\]
\end{cor}
\begin{proof}
The cycle class map preserves products, pullbacks between smooth
varieties and rational linear combinations. Apply Proposition~\ref{div}.
\end{proof}
For instance, the pullback of $\theta^2$ by any signed sum of
Abel--Jacobi maps has zero image. A particular inverse-image locus still
requires a justification that its fundamental class is this pullback
up to the stated scalar. Excess dimension and selection of components
can both invalidate such an identification.

\lead{An example with cancellation.}
Let $C$ be hyperelliptic with quotient $h:C\to\mathbb P^1$ and
involution $\iota$. In $C^2$ the divisor $h(p)=h(q)$ is the sum of
$\Delta$ and the graph of $\iota$. At the generic point of each
component the cover is unramified, so each multiplicity is one.
Its total class is $2\eta_1+2\eta_2$ by pullback from $(\mathbb P^1)^2$.
Hence the two mixed classes are $\delta_{12}$ and $-\delta_{12}$.
This example exhibits cancellation in degree two. Both graphs are still
divisors, so their products in disjoint pairs yield no exceptional class.

\lead{What affine equations imply.}
If a nonzero rational function on $C^4$ is regular on a product of
affine opens, its entire polar divisor is supported over boundary points.
The total zero divisor has the same class, a combination of the
$\eta_i$. Subtracting any boundary components preserves this conclusion.
The product of two such full divisor classes therefore has zero
$(1,1,1,1)$ component. Selecting an individual component is a different operation.

\begin{prop}\label{residual}
Every integral surface $Z\subset C^4$ occurs with multiplicity one
in some proper intersection of two divisors.
\end{prop}
\begin{proof}
For very ample $A$ and $m$ large, $\mathcal I_Z(mA)$ is globally
generated. Take a nonzero section. Its divisor has finitely many prime
components, none contained in $Z$. A general second section avoids
vanishing identically on each, since the base locus is $Z$. Choose
both sections general so that their images span the two-dimensional
conormal fibre at a fixed smooth point of $Z$, possible by generation.
They then span at the generic point. Nakayama's lemma gives the full
ideal there, hence multiplicity one.
\end{proof}
\noindent Thus if $Z$ contributes, the residual cycle in this construction
has exactly the opposite triple. Restricting attention to components
of complete intersections places no restriction on the possible $Z$
unless the permitted divisors are constrained further.
\nextpage
\section{More factors and the two-block contraction}
Let $n\ge4$ and consider surfaces on $C^n$. In degree $2n-4$ the
summands with four $H^1$ factors have a point class in every other
position. They form, on Hodge classes, the space
\[
 M_n=\bigoplus_{I\subset\{1,\ldots,n\},\ |I|=4} T_I ,
 \qquad T_I\simeq T .
\]
A summand is extracted by projecting to the four selected factors,
integrating over the other factors and applying $t$. Integration sends a
point class to $1$. Conversely, exterior product with points inserts any
class in a single chosen summand. Both operations preserve algebraicity.
Consequently the analogous space for algebraic classes is the direct
sum of the corresponding algebraic subspaces. Products of $n-2$ divisors
give zero exceptional projection in each summand. Indeed their classes
are invariant under the full symplectic group, since each mixed divisor
component is a polarization. Alternatively, in a product of mixed
diagonals, contraction at a twice-used index joins two edges by the
identity tensor. Closed loops give scalars and the four remaining ends
form two pairs. A point factor already uses the full degree of its slot.

\begin{theorem}\label{orbit}
Let $G\le S_n$. Apply the triple $\D_I$ in every summand of $M_n$.
For one representative $I$ of each orbit of four-element sets, let
$r_I$ count the orbits of its setwise stabilizer $G_I$ on the three
matchings of $I$. The joint rank on $M_n^G$ is
\[
  2\sum_{I\ {\rm mod}\ G}(r_I-1).
\]
For algebraic classes replace $2$ by $\dim E_\alg$.
\end{theorem}
\begin{proof}
Only the degree-one factors contribute permutation signs. Use
Theorem~\ref{joint} independently on each summand, then average over $G$.
An invariant assignment on an orbit is determined by a $G_I$-fixed
triple at $I$. Its $r_I$ entries, one per orbit of matchings, satisfy
one linear relation with coefficients the orbit sizes. This gives the
formula over $\Q$, also for algebraic classes.
\end{proof}

\lead{Two blocks.}
Partition the indices into blocks of sizes $a,b\ge2$. For each choice
of two slots in each block apply the detector pairing within blocks.
Write $F$ for the sum of those $\binom a2\binom b2$ values.
Every block-preserving permutation fixes $F$, because the detector
already includes the graded signs. On the fixed space of \emph{any}
$G\le S_a\times S_b$, $F$ has image $E$. To see this, place a preimage
of $x\in E$ in one such summand and average over $G$. The value remains
$x$. The same proof gives precisely $E_\alg$ on algebraic classes.

For $a=b=3$ this proves the rank-two assertion on the nine-summand,
$72$-dimensional space for all $60$ subgroups at once. A three-cycle
inside a block can move the selected pair to a different summand.
It need not act on four fixed slots as in Theorem~\ref{rank}.

For the full $S_3\times S_3$ there are also two orbits of four-sets
of types $(3,1)$ and $(1,3)$. Each has a stabilizer transitive on
its matchings. On type $(2,2)$ the stabilizer fixes the within-block
matching and interchanges the other two. The joint rank of
Theorem~\ref{orbit} is therefore $2(0+0+1)=2$.

\nextpage
\section{Evaluation by Abel--Jacobi sums}
We check that the sum in \S7 is the one obtained by pairing with
exceptional classes. This also specifies the normalization without a
choice of projectors over a splitting field. Use the intersection pairing
$\psi$ on $H^1(C)$ and the induced symmetric form
\[
 G(u\wedge v,w\wedge x)=
 \psi(u,w)\psi(v,x)-\psi(u,x)\psi(v,w)
\]
on $W$. Under the principal polarization of the Jacobian,
$\psi$ identifies the line of $\theta$ with the inverse alternating
tensor up to scale. Thus contraction with $\psi$ on $W$ is proportional
to $G(-,\theta)$.

Identify $W\otimes W$ with $\End(W)$ via $G$. In the four summands of
Lemma~\ref{dim} the form $G$ is orthogonal and nondegenerate on each,
since the summands are inequivalent and self-dual. On $U$ the pairing
$G\otimes G$ becomes the trace pairing on diagonal scalar operators
with weights $1,9,9,9$. The subspace $L$ is spanned by the projector
onto $\Q\theta$ and the identity operator. It is nondegenerate, so
$L^\perp$ inside $U$ represents $E$ canonically for this pairing.
The mixed polarization identifies $V^*$ with $V$ up to scale via
$\psi$, so its exterior square indeed induces a scalar identity.
Every $\xi\in L^\perp$ lies in
$\ker G(-,\theta)\otimes\ker G(-,\theta)$.

\begin{prop}\label{evaluation}
Number the first block before the second. Let $s:C^{a+b}\to X^2$ sum the Abel--Jacobi images in each of the
two blocks separately. For a surface class $z$ write $F(z)$ for $F$ of its projection to $M_{a+b}$. For $\xi\in L^\perp$,
\[
 \int_{C^{a+b}} z\smile s^*\xi
    = (G\otimes G)\bigl(F(z),\xi\bigr),
\]
where the right side can use any lift of $F(z)$ to $U$.
\end{prop}
\begin{proof}
On one block the pullback of $u\wedge v$ is the sum of
$\psi(u,v)\eta_i$ over single slots and
$u_i v_j-v_i u_j$ over $i<j$, with products in increasing order.
The single-slot terms disappear for primitive inputs by contraction.
Therefore only two distinct slots from each block occur in $s^*\xi$.
At each such selection, its four degree-one entries are exactly
$j(\xi)$ from \S3. Complementary degree forces the unused slots in
$z$ to carry points. Reordering the two lists of four odd entries
to pair corresponding slots contributes $(-1)^6=1$. For each selected
pair, evaluation against $u_i v_j-v_i u_j$ gives the determinant defining
$G$. This yields $q$ on the four entries of $z$ without any additional
factor. Sum over the selections and use orthogonality to $L$.
\end{proof}

\lead{A practical consequence.}
A proposed two-block surface can be tested against two independent
elements of $L^\perp$. Both numbers vanish precisely when its summed
exceptional projection vanishes. Individual projections can cancel,
so a nonzero value on one selection is insufficient in general.
For $a=b=2$ there is just one selection and this qualification disappears.

\lead{Reduction to a surface on four factors.}
If $F([Z])\ne0$ for an integral surface on $C^{a+b}$, then some
projection to four selected factors has nonzero exceptional value.
Its image must be a surface, since a drop in dimension makes the
proper pushforward zero. Thus the pushforward is the positive generic
degree times the class of an integral surface on $C^4$.
Conversely, embed a contributing surface on four factors by adjoining
fixed points. Every other selection has a fixed point in a selected
position, so its fourfold mixed component vanishes. Hence larger powers
can help construct a surface, but they do not change the existence
question for a nonzero value of this test.

\nextpage
\section{An intersection test on the curve product}\label{tests}
For $z\in B^2(C^4)$ write $v=t(z)$ and let $c=(123)$. Our input is
the difference $y=v-\rho(c)v$. Put $\langle u,w\rangle=\int_{C^4}u\smile w$
and abbreviate the matching classes of \S3 to $b_1,b_2,b_3$ in the
order $12|34,13|24,14|23$. Compute
\[
 h=\langle y,y\rangle,\qquad u_i=\langle y,b_i\rangle,\qquad
 \Delta(z)=72h-\sum_{i=1}^3u_i^2 .
\]
Only two $u_i$ are needed since their sum is zero. For an algebraic
surface all inputs are intersection numbers. In particular, put
$w=z-\rho(c)z$. The projector $t$ is self-adjoint by complementary
degrees and commutes with permutations. Thus $h=\langle w,t(w)\rangle$
and $u_i=\langle w,b_i\rangle$. The point and diagonal correspondences
of \S3 suffice to evaluate them, including when excess intersections
require the intersection product.

\begin{theorem}\label{surface-test}
$\Delta(z)\ge0$, with equality exactly when $d_p(z)=0$ for every
matching $p$. For an integral cycle $\Delta(z)$ is an integer.
\end{theorem}
\begin{proof}
The pairing is positive definite on $T$. Indeed the ample class
$\eta_1+\cdots+\eta_4$ annihilates $T$ by degree, so these real
$(2,2)$ classes are primitive in middle degree. The assertion follows
from the Hodge--Riemann bilinear relations \cite[Thm.~1.14]{Voisin}.

The intersection matrix of the $b_i$ is
\[
 M=72 I_3-8\,\mathbf e\mathbf e^t,\qquad \mathbf e=(1,1,1)^t.
\]
On $C^2$, $\delta^2$ has degree $-8$ since the diagonal has
self-intersection $2-2g$ and we subtract the two point classes.
This gives $64$ on the diagonal of $M$. For two distinct matchings
their edges form a four-cycle. Integrating out a vertex incident to
two edges replaces $\delta_{ij}\delta_{jk}$ by $\delta_{ik}$, since
the middle projector is idempotent under composition. Twice doing so
leaves $\delta^2$, giving $-8$.

The sum of the $b_i$ is fixed by $c$, so $u=(u_i)$ has sum zero.
The projection of $y$ onto $P$ therefore has squared norm
$u^tM^{-1}u=\sum_i u_i^2/72$. Thus $\Delta(z)$ is $72$ times the
squared distance from $y$ to $P$. Theorem~\ref{joint} gives
$\ker\D=P\oplus N$, and $c$ fixes $N$ pointwise. Consequently
$\D(v)=0$ implies $y\in P$. Conversely, $y\in P$ forces $\D(v)$
to be fixed by a cyclic permutation of the entries. Its entries sum
to zero, so they vanish. Integrality follows from the integral
correspondence defining $t$ and the integral $b_i$.
\end{proof}

\lead{Computing with a given surface.}
Let $\pi_i$ forget slot $i$ and $\iota_i$ insert $o$ there. On classes
of cycles set
\[
 T_i(w)=w-\pi_i^*\iota_i^*w-\iota_{i*}\pi_{i*}w.
\]
The two terms removed are exactly the components of degree zero and
two in that slot, respectively. Thus $t(w)=T_1T_2T_3T_4(w)$. This gives
a calculation by restrictions, projections and intersections, with
refined pullback if the surface lies in the chosen slice.

For example, take the surface $(p,p,q,q)$ with $p,q$ varying in $C$.
Its class $z=[\Delta_{12}][\Delta_{34}]$ has $t(z)=b_1$. We get
$h=144$ and $u_i=72,-72,0$ in some order. The difference has positive
square, yet $\Delta=0$. The subtraction removes the divisor products.

\nextpage
\section{Individual projections and a spanning criterion}
For each $p$ let $s_p$ exchange the two indices of either edge of $p$.
Set
\[
 v_p=v+\rho(s_p)v,\qquad m_p=(\langle v_p,b_i\rangle)_{i=1}^3,\qquad
 \mu_p=\langle v_p,v_p\rangle-m_p^t M^{-1}m_p .
\]
Here $M^{-1}=I_3/72+\mathbf e\mathbf e^t/432$. Denote by
$\|\cdot\|_E^2$ the form $G\otimes G$ on the representative in
$L^\perp$ from \S8.

\begin{theorem}\label{individual}
For each matching $\mu_p=\|d_p(z)\|_E^2$, and
$\Delta(z)=36\sum_p\mu_p$. With the matchings in the order of \S9, set
\[
 \Gamma(z)=4\mu_1\mu_2-(\mu_3-\mu_1-\mu_2)^2.
\]
Then $\Gamma(z)\ge0$, with strict inequality exactly when the three
projections span $E$. For an algebraic $z$, strict inequality implies
$E_\alg=E$.
\end{theorem}
\begin{proof}
Start with $p=12|34$. The map $j$ of \S3 is adjoint to $q$ for
the cup form on $T$ and $G\otimes G$ on $U$. Indeed the two alternations
give the two determinants of \S8, with total reordering sign $+1$.
Thus $qj=4$ makes $G\otimes G$ positive definite on rational Hodge
tensors in $U$. On $T$ we have
\[
 jq=(1+\rho((12)))(1+\rho((34)))=2(1+\rho((12))),
\]
since $(12)(34)$ acts trivially by \S4. In particular $v_p=jq(v)/2$.
Write $q(v)=l+x$ with $l\in L$ and $x\in L^\perp$. Then $j(l)\in P$,
while $j(x)\perp P$ by adjunction and $q(P)=L$. Subtracting the
orthogonal projection onto $P$ leaves $j(x)/2$, of squared norm
$\|x\|_E^2$. Permutation gives the other two formulas.

Write $r=v-\operatorname{proj}_P v$. Projection commutes with $\rho$.
On $P^\perp$ the group-algebra identity
\[
 \sum_p(1+\rho(s_p))^2=2(1-\rho(c))^*(1-\rho(c))
\]
holds. Both sides vanish on the sign line. On each standard copy the
three reflections sum to zero and $\rho(c)+\rho(c)^{-1}=-1$, so both
sides are $6I$. Pair with $r$ to get $\sum_p\mu_p=2\Delta(z)/72$.
Finally $d_3=-d_1-d_2$, so $\Gamma$ is four times the Gram determinant
of the first two values. Apply Lemma~\ref{algmaps} for the last claim.
\end{proof}

\lead{Two examples in the split representation.}
Use $a,b$ from \S4, with each alternating form normalized on the
standard basis and the product polarization. Direct contraction gives
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Tensor & $(\mu_1,\mu_2,\mu_3)$ & $\Delta$ & $\Gamma$ & Span dimension\\
\midrule
$a\otimes a\otimes b$ & $(0,96,96)$ & $6912$ & $0$ & $1$\\
$a\otimes(a+b)\otimes b$ & $(96,96,288)$ & $17280$ & $27648$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
\noindent In the first row the last two values of $\D$ are nonzero and
opposite. In the second row any two are independent. These examples
illustrate the tests. We assert neither rational descent of the displayed tensors
nor a surface realizing either one.
\nextpage
\section{Comparison with the primitive action}
We compare the three squared norms of Theorem~\ref{individual} with the invariant
$D$ of \cite[(1)--(2), \S5]{powers}. Throughout this section $\theta$
is the canonical principal polarization, so $\int_X\theta^4=24$.

For $z\in B^2(C^4)$ write $v=t(z)$. For each matching $p$ put
$\alpha_p=q(\rho(g)v)$, where $g$ carries
$p$ to $12|34$. On $W_0=\ker G(-,\theta)$ define
\[
 Z_p(w)=(\pr_2)_*\bigl(\pr_1^*(w\theta^2)\smile\alpha_p\bigr),
 \qquad
 D_p=\frac{27\operatorname{tr}(Z_p^2)-\operatorname{tr}(Z_p)^2}{81}.
\]
Here the traces are ordinary traces on $W_0$. The operator preserves
$W_0$ by equivariance. It acts by scalars on its three split summands.
Each has dimension nine, so $D_p$ equals three times the sum of the
squares of the three scalars minus the square of their sum. In the
cubic-field setting of \cite{powers} this is exactly $D(\alpha_p)$.

\begin{prop}\label{compare}
For every $z\in B^2(C^4)$ one has
\[
                  3D_p=4\mu_p,\qquad \Delta(z)=27\sum_p D_p.
\]
\end{prop}
\begin{proof}
Write $\ell(u\wedge v)=\psi(u,v)$. In a symplectic basis $e_i,f_i$
for $\psi$ we have $\theta=\sum_{i=1}^4 e_i\wedge f_i$ and
$\ell=G(-,\theta)$. For $\beta,\gamma\in W$ one has
\[
 \int_X\beta\gamma\theta^2
      = 2\bigl(\ell(\beta)\ell(\gamma)-G(\beta,\gamma)\bigr).
\]
Indeed, on four degree-one entries the integral divided by two is
the alternating sum of the three products of pairings with signs
$+,-,+$. To see this, expand $\theta^2$ on basis entries.
A nonzero term requires two complete symplectic pairs in some order,
and the complementary two pairs occur twice. Taking $\gamma=\theta$
gives $\int_X\beta\theta^3=6\ell(\beta)$. Thus $W_0$ is the primitive
part and the form on it is $-2G$.

Let $a_1,a_2,a_3$ be the scalars on $W_0$ of the $G$-operator
representing $\alpha_p$, and put $\bar a=(a_1+a_2+a_3)/3$.
Passing to $L^\perp$ removes the polarization component and replaces
$a_i$ by $a_i-\bar a$, by the weights in \S8. Thus
\[
 \mu_p=9\sum_i(a_i-\bar a)^2,\qquad
 D_p=3\sum_i\bigl(-2a_i+2\bar a\bigr)^2.
\]
Indeed $Z_p$ acts by $-2a_i$ on the respective summands.
Comparing the two expressions gives $3D_p=4\mu_p$.
Now apply Theorem~\ref{individual}.
\end{proof}

\lead{What one nonzero image gives.}
Suppose $z$ is algebraic and $\Delta(z)>0$. Some $\alpha_p$ is then
algebraic by Lemma~\ref{algmaps} and lies outside $D^2(X^2)$. Suppose also that
$H$ has simply connected cover $\operatorname{Res}_{F/\Q} H'$,
where $F$ is a totally real cubic field and $H'$ is an inner form of $\SL_2$
over $F$. Then \cite[Thm.~1.1]{powers} implies algebraicity of all
rational Hodge classes on all powers of $X$. The separate condition
$\Gamma(z)>0$ tests whether the three images already span $E$
before any composition.
\nextpage
\section{Scope, sources and verification}
Application to a specific fibre requires checking the group hypothesis
in \S1. The divisor-product calculation only needs scalar mixed divisors.

\lead{Related work.}
Galluzzi \cite{Ga} describes the primitive invariants on the square.
For tensor generation and the symmetric quartic see \cite[\S\S1, 3]{powers},
including its discussion of \cite{BB,Sa}. Our focus is the joint map and
its three norms on $C^4$. Zheng \cite{Z} reports algebraic exceptional
classes under additional quaternionic hypotheses. We use no such existence result.

\lead{Revision history.}
This note reworks the withdrawn November manuscript \cite{old}.
It removes the proposed exhaustive list of geometric constructions
and the fibre-specific Galois argument. In the notation of
\cite[(4.6)]{BHPS}, after multiplying the polynomial in parentheses by
$64$, dividing out $x$ and putting $t=2$, the leading coefficient is
$64(2)-108=20$. The earlier value $40$ changes the polynomial.
No claim about the Galois group at that fibre is used here.

\lead{Reproducibility and authorship.}
Two optional SymPy scripts check the linear algebra.
\texttt{check.py} starts from pairings. \texttt{independent.py} recovers
invariants from six root operators on 216 weight-zero coordinates and
checks the norm and comparison formulas as matrices.
J. Vincent Santini directed the project. ChatGPT developed the simultaneous
and higher-power formulations, revised the proofs, wrote both scripts
and drafted the text. No independent human review is claimed.

\begingroup\linespread{1.0}\small
\renewcommand{\refname}{References}

\endgroup

\begin{thebibliography}{BHPS}
\raggedright\setlength{\itemsep}{1.8pt}\setlength{\parsep}{0pt}
\bibitem[BB]{BB}
D. Bhattacharjee and U. Bhattacharya, \emph{Hodge classes beyond the Weil lines},
v1.0.1 (2026), \href{https://doi.org/10.5281/zenodo.23885397}{doi:10.5281/zenodo.23885397}.
\bibitem[BHPS]{BHPS}
T. Bouchet, J. Hanselman, A. Pieper and S. Schiavone,
\emph{Mumford-type Shimura curves contained in the Torelli locus},
\href{https://arxiv.org/abs/2510.00093v2}{arXiv:2510.00093v2} (2025), (4.6) and \S5.1.
\bibitem[G]{Ga}
F. Galluzzi, \emph{A geometric description of Hazama's exceptional classes},
Boll. Unione Mat. Ital. (8) \textbf{3-B} (2000), 727--737.
\bibitem[H]{Ha}
F. Hazama, \emph{Algebraic cycles on certain abelian varieties and powers of special surfaces},
J. Fac. Sci. Univ. Tokyo Sect. IA Math. \textbf{31} (1984), 487--520.
\bibitem[MZ]{MZ}
B. J. J. Moonen and Yu. G. Zarhin,
\emph{Hodge classes on abelian varieties of low dimension},
Math. Ann. \textbf{315} (1999), 711--733.
\href{https://arxiv.org/abs/math/9901113}{arXiv:math/9901113}.
\bibitem[Sa]{Sa}
K. Saller, \emph{Powers of abelian fourfolds of Mumford type: a K3 criterion for the Hodge conjecture and explicit K3 partners},
v1 (2026), \href{https://doi.org/10.5281/zenodo.24214893}{doi:10.5281/zenodo.24214893}.
\bibitem[S1]{old}
J. V. Santini, \emph{Complete intersections and tautological cycles cannot
carry the exceptional classes in Moonen--Zarhin case (d)},
\href{https://www.alphaxiv.org/abs/2611.tautological-cycles-exceptional-classes}{alphaXiv, 28 November 2026} (withdrawn).
\bibitem[S2]{powers}
J. V. Santini, \emph{From one correspondence to all powers of a Mumford fourfold},
\href{https://hexagonmath.org/2612.11244v1}{hexagon:2612.11244v1} (2026).
\bibitem[V]{Voisin}
C. Voisin, \href{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/verbanianotes.pdf}{\emph{Algebraic geometry versus K\"ahler geometry}},
lecture notes, \S1.5.1, Theorem~1.14.
\bibitem[Z]{Z}
D. Zheng, \emph{The Hodge conjecture for powers of Mumford's fourfolds},
\href{https://hexagonmath.org/2612.06044v1}{hexagon:2612.06044v1} (2026).
\end{thebibliography}
\end{document}